\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Lean 4 formalization of the exclusion of three consecutive powerful numbers},pdfauthor={Xiru An}}
\newcommand{\src}[2]{\href{https://github.com/dawncx0825/JSP-000300-Lean/blob/d1344db5b7ea267daa381975388b9969ba17aa5e/#1}{\texttt{#2}}}
\newcommand{\Pow}{\operatorname{Powerful}}
\title{A Lean 4 formalization of the exclusion of three consecutive powerful numbers}
\author{Xiru An}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We describe a Lean 4 formalization of the consecutive-integer case
of the Erd\H{o}s--Mollin--Walsh conjecture. The mathematical proof
is due to OpenAI. The formalization combines spectral estimates
with an alternative certified search. We explain the role of the
squarefree part of the middle term, trace the coverage of the finite
ranges through the final proof term, and give instructions for
rebuilding the theorem and checking its statement.
\end{abstract}

\section{The formal target}
Theorem 1.1 of OpenAI's paper~\cite{oai} supplies the mathematical
result. This note concerns the step-one formalization for
Erd\H{o}s problem 364~\cite{fc}. It makes no priority claim for
the mathematics and does not address progressions of arbitrary step.

For $m\in\mathbb N$, write $\Pow(m)$ when every prime dividing
$m$ has its square dividing $m$. The definition of
\texttt{Nat.Powerful} in \src{JSP300/Basic.lean}{Basic.lean}
quantifies over the finite set \texttt{m.primeFactors}. This set is
empty at $0$ and $1$, so both satisfy the predicate. The declaration
\src{relative/Solution.lean}{Erdos364.erdos\_364} proves
\[
 \neg\exists t\in\mathbb N,\quad
 \Pow(t)\land\Pow(t+1)\land\Pow(t+2).
\]
The starts $t=0,1$ both fail at $2$. The declaration
\src{tests/Statement.lean}{StatementCheck.\allowbreak definition\_eq}
checks by reflexivity that the predicate coincides with a separate
restatement of the definition. The same file derives
\texttt{StatementCheck.original} from the main theorem.

\section{Centering and the squarefree part}
Set $n=t+1$. The predicate \texttt{Triple} requires $n>1$ and
powerfulness of $n-1,n,n+1$. No powerful integer is $2$ modulo $4$.
Every triple of consecutive residues except $3,0,1$ contains $2$,
so $4\mid n$. These reductions are
\texttt{centered} and \texttt{Triple.four} in
\src{JSP300/Basic.lean}{Basic.lean}.

A positive powerful center admits a unique representation
\[
 n=a^2b^3,\qquad a,b>0,\qquad b\ \text{squarefree}.
\]
Indeed, let $b$ contain exactly the primes of odd valuation in $n$.
Each such valuation is at least three, so division by $b^3$ leaves
a square. Conversely, reducing all valuations modulo two recovers
$b$ and then determines $a$. In the code these steps correspond to
\texttt{decompose}, \texttt{Rep.parity} and \texttt{Rep.unique}.
There is no coprimality assumption on $a,b$. For example, $32$ has
$a=b=2$.

\section{From the analytic estimate to the search}
The file \src{relative/Height364.lean}{Height364.lean}
derives a comparison from prime estimates for the split and inert
classes, then obtains a frame estimate and a height bound. In the
notation above the bound in the proof map~\cite{repo} is
\[
 n b^3\le 2^{114}, \qquad\text{hence}\qquad a b^3\le2^{57}.
\]
The latter inequality follows by taking a square root. For a
powerful right neighbor write $n+1=c^2d^3$ with squarefree $d$.
Any remaining triple must then satisfy
\[
 d^3c^2-b^3a^2=1
\]
as well as the powerfulness of $n-1$. The search uses information
from the left neighbor in addition to the equation.

The weaker height estimate alone does not give the search range
used below. The sharpened estimates include
\src{relative/SharpHeight.lean}{budget14} and
\src{relative/ThreeIndex.lean}{Three.budget}.
With the frame estimate, the latter gives
\src{relative/Window12.lean}{kernel12}, namely $b<4096$ for
a triple and a representation as above.
The case $b=1$ has a square center and is excluded separately.
The formal construction uses the specialized proof of the analytic
estimates in the repository, including adaptations of OpenAI's
Beal development~\cite{credits}. This note summarizes the interface
to those estimates and leaves their full derivation to the cited sources.

\section{Coverage of the finite ranges}
To audit completeness it helps to follow the proof term from the
last file backwards. The file \src{relative/Solution.lean}{Solution.lean}
uses the following expression inside the namespace \texttt{Erdos364}.
\begin{small}
\begin{verbatim}
Relative.remaining64 (Finite.forms32 Relative.Three.budget)
\end{verbatim}
\end{small}
Here \texttt{Finite.Block} denotes a proof obligation for a
half-open range of $b$. The file
\src{relative/Reduce64.lean}{Reduce64.lean} reduces the theorem
to the block $[32,64)$. The other ranges enter as follows.
\begin{itemize}
\item \src{relative/Window12.lean}{remaining12} combines the
square-center exclusion and the initial small cases with the window
$[257,400)$. The two required inputs are $[5,257)$ and $[400,4096)$.
\item \src{relative/CompleteIntervals.lean}{lowerRange} joins the
blocks $[5,32)$, $[32,64)$, $[64,128)$ and $[128,257)$.
The declaration \texttt{upperRange} in the same file joins the
successive high blocks through $4096$.
\item \src{JSP300/PartitionForms32.lean}{forms32} supplies the
remaining block. Its cases include immediate square-factor
obstructions, such as $4\mid 32$ and $9\mid63$, together with
checked exclusions for squarefree parameters.
\end{itemize}
For clarity, a divisibility obstruction in the last item applies to
$b$ itself. The left endpoint $b=32$ fails squarefreeness, whereas
$b=33$ requires the separate \texttt{FormB33.checked} argument.
The interval joins ensure that no intervening parameter is lost.
The repository also checks a table of 46 center exclusions.
The final argument does not assume that this table lists every
candidate~\cite{repo}.

\section{Reproduction and attribution}
Use Lean 4.34.1, the pinned Lake manifest, Bash, Python 3.9 or newer,
\texttt{shasum} and \texttt{/usr/bin/time}. From a fresh checkout of
the \href{https://github.com/dawncx0825/JSP-000300-Lean}{public repository}, run
\begin{small}
\begin{verbatim}
git checkout d1344db5b7ea267daa381975388b9969ba17aa5e
lake exe cache get
bash scripts/independent.sh
\end{verbatim}
\end{small}
The script verifies the inputs, builds the proof dependencies in a
separate output directory and compiles the statement check. A
subsequent project rebuild~\cite{audit} reports 1,553 modules,
of which 736 are upstream OpenAI modules. The axiom reports for
the target and its restatement list \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. These are
project verification records. They do not constitute independent
human review.

\paragraph{Contributions and AI assistance.}
OpenAI supplied the mathematical proof, upstream modules and
original certificate inputs. The Formal Conjectures Authors supplied
the definitions and target. Xiru An directed the formalization.
OpenAI Codex developed the local Lean proofs, search routines,
generators and verification code, and drafted this account from
the public project records. File-level adaptations and Apache 2.0
notices are documented in the repository~\cite{credits}.

\end{document}